\RequirePackage{fix-cm}
\documentclass[a4paper,11pt,twoside]{article}
\pdftrailerid{\pdfmdfivesum file{main.tex}}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,graphicx,xcolor,caption,fancyvrb,upquote,needspace}
\usepackage{microtype}
\usepackage[a4paper,textwidth=152mm,textheight=239mm,hcentering,top=28mm,
  headheight=14pt,headsep=10mm,footskip=12mm]{geometry}
\usepackage{titlesec,fancyhdr}
\usepackage[pdfencoding=auto,psdextra,bookmarksopen,bookmarksnumbered,hidelinks,
 pdftitle={Langton's ant need not build a highway},
 pdfauthor={Benjamin Gundersen},
 pdfsubject={An expanding square spiral from 741 black squares.},
 pdfkeywords={Langton's ant, highway conjecture, cellular automata, Lean}]{hyperref}
\usepackage{orcidlink}
\skip\footins=14pt plus 3pt minus 2pt
\newcommand{\papertitle}{Langton's ant need not build a highway}
\fancypagestyle{opening}{\fancyhf{}
  \fancyfoot[C]{\small\thepage}}
\titleformat{\section}[block]{\centering\large\scshape}{\thesection.}{.55em}{}
\titlespacing*{\section}{0pt}{15pt plus 2pt minus 1pt}{9pt}
\newcommand{\plate}[3]{\par\addvspace{12pt}\noindent
 \begin{minipage}{\linewidth}
 \centering #2
 \captionof{figure}{#3}\label{fig:#1}
 \end{minipage}\par\addvspace{12pt}}
\newtheoremstyle{plainpaper}{9pt}{9pt}{\itshape}{}{\scshape}{.}{.55em}{}
\theoremstyle{plainpaper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\walk}[1]{\mathcal L_{#1}}
\newcommand{\R}{\mathsf{R}}
\newcommand{\Le}{\mathsf{L}}

\newcommand{\gridfont}{\fontsize{9.3}{6.95}\selectfont}
\newcommand{\codefont}{\fontsize{9.75}{11.2}\selectfont}
\definecolor{indigo}{HTML}{184A7D}
\newcommand{\bcheck}[1]{\hyperlink{check.#1}{B.#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{opening}
\enlargethispage{\baselineskip}
\pdfbookmark[1]{\papertitle}{title}
\begin{center}
 {\fontsize{23.4}{28}\selectfont\papertitle\par}
 \vspace{7pt}
 {\large Benjamin Gundersen\rlap{\kern.28em\raisebox{.25em}{\orcidlink{0009-0006-1356-3015}}}\par}
 \vspace{1pt}
 {\small University of Zurich\quad \href{mailto:benjamin.gundersen@uzh.ch}{benjamin.gundersen@uzh.ch}\par}
\end{center}
\begin{list}{}{\leftmargin=18pt\rightmargin=18pt\topsep=3pt}
\item\small

\textsc{Abstract.}\enspace
We give a configuration of 741 black squares from which Langton's
ant traces an expanding square spiral. Its turns never become
periodic. This disproves the highway conjecture. On an all-white
grid, the ant eventually repeats a block of 104 turns forever,
tracing a diagonal strip called a highway. The conjecture predicts
that the ant builds this same highway whenever only finitely many
squares are initially black.
Although each lap of the spiral takes 128 more steps than the last, the list of
turns at each square is copied from a square two rows and two
columns away on the preceding lap. Starting from one computed lap, we use this correspondence
to prove by induction that the colors left by each lap force all the
turns of the next. AI agents played a central role in
the discovery and proof. The argument, including its finite calculations,
has been formalized in Lean~4.\footnote{\,\emph{Code and Lean proof}\quad
\url{https://github.com/404RubberDuck/langton-ant}}
\end{list}

\section{The counterexample}\label{sec:board}
Langton's ant~\cite{langton} moves on an infinite grid
of black and white squares. It turns $90^\circ$ right on white
or $90^\circ$ left on black, flips the color of the square it
occupies and moves one square in the new direction. Write $a(t)$
for the turn at step $t$, counting from zero.

On an all-white grid, after an irregular beginning, the ant repeats
a block of 104 turns forever. Each repetition
restores its heading and moves it two squares horizontally and two
vertically, extending a diagonal strip called a \emph{highway}~\cite{gale}.
The highway conjecture predicts that the ant eventually builds
this same highway whenever only finitely many squares are initially
black~\cite{gmg,lutfalla}. From then on, turns
104 steps apart must agree.

Figure~\ref{fig:spiral} shows a walk in which the ant keeps going
around four corners, each time a little farther out. We call one
trip around the four corners a \emph{lap}.

\begin{theorem}\label{thm}
Start the ant at $(-8,40)$ facing north, with the 741 black
squares specified in Appendix~\ref{app:grid}. It traces an expanding square spiral.
The first lap takes $2{,}488$ steps and each successive lap takes
128 more. The turns on each lap are given by~\eqref{eq:lap}.
For every positive integer $P$ there are arbitrarily large $t$
with $a(t+P)\ne a(t)$.
\end{theorem}

\plate{spiral}{\includegraphics[width=\linewidth]{art/spiral.pdf}}{The starting board and the ant's walk, all at the same
scale. The blue line marks the white starting square.
The arrows show the direction of travel. At right, the eighth lap is
drawn in darker ink and ends at the solid dot.}

\section{The turns of the spiral}\label{sec:spiral}
Number the squares by $(x,y)$, with $x$ increasing eastward and $y$
northward. Start at $(-8,40)$ facing north. Run the ant for $2{,}488$
steps on the board in Appendix~\ref{app:grid}, recording $\R$ for a right turn and $\Le$ for a left turn.
This first trip around the spiral, \emph{lap~0}, ends at
$(-10,42)$ facing north. The ant is now two squares west and two
north of its start. How can the colors it leaves behind make
the next lap longer?

\medskip\noindent
\emph{Three blocks.}\enspace
Follow the drawing of lap~0 in Figure~\ref{fig:pieces}, starting
near the top. The first 303 turns take the ant around the northwest
corner. Call this block $B$. The next 352 turns take the ant down
the west side. They consist of eleven copies of the same block
\[
 V=\mathtt{RRRLRLLL\,LRRRRLRL\,LLLRLRRR\,RLLLLRLR}.
\]
We call $V$ a \emph{connector} and a sequence of consecutive
connectors a \emph{run}. We write $V^m$ for $m$ copies of this
32-turn block, so the west run is $V^{11}$.

The southwest and southeast corners both repeat $B$. Repeating
a block means making the same turns. Entering it with a different
heading rotates the drawing. The northeast corner uses a longer
block $A$ of 363 turns. The south, east and north runs each have
nine connectors. The entire lap is therefore
\[
 B\ V^{11}\ B\ V^9\ B\ V^9\ A\ V^9.
\]
Appendix~\bcheck{1} verifies this decomposition and the motions in
Figure~\ref{fig:pieces}.

\plate{pieces}{\includegraphics[width=\linewidth]{art/pieces.pdf}}{At left, the turns of lap~0 grouped into corners and
runs. At right, each block starts at $(0,0)$ facing north. The open
circle marks its start and the solid dot its end. The last two
columns give the final position and heading. The drawing of $V$ is
magnified.}

\noindent
For a six-color variant of Langton's ant, an earlier
construction~\cite{lutfalla} joins four corners with repeated links
to form a growing rectangle. Our spiral uses the same geometric
idea under the original two-color rule.
\medskip

\noindent
\emph{Lengthening a lap.}\enspace
A connector entered facing north ends four squares to the west,
again facing north. Rotating this drawing shows that $V$ always
takes the ant four squares to its left and restores its heading.
The first $B$
leaves the ant facing west, so each connector on the west side
takes it four squares south.

\Needspace{8\baselineskip}
If the ant begins its next lap with $B$, the northwest corner will
be two squares farther left and two higher. For the southwest corner
to move two squares left and two \emph{lower}, the west run must
reach four squares farther south. One additional $V$ does exactly
this without changing the heading at the next corner.

This suggests adding one connector to each of the four runs
each time around the spiral. For $k\geq0$ we therefore
\emph{propose} the sequence of turns
\begin{equation}\label{eq:lap}
 \walk{k}=B\ \underbrace{V^{11+k}}_{\text{west}}\ B\
 \underbrace{V^{9+k}}_{\text{south}}\ B\ \underbrace{V^{9+k}}_{\text{east}}\ A\
 \underbrace{V^{9+k}}_{\text{north}} .
\end{equation}
Each run still ends with the same heading, so the ant enters each
corner facing the same way on every lap. The four extra connectors
add $4\cdot32=128$ steps. Their displacements are four squares
south, east, north and west, which cancel. Each lap ends two
squares west and two north of its start, facing north.
The proposed lap~$k$ therefore begins at $(-8-2k,40+2k)$.
The number of steps before it begins is
\[
 t_k=\sum_{i=0}^{k-1}(2488+128i)=64k^2+2424k.
\]

\noindent
\emph{How the corners move.}\enspace
A corner keeps its turns and entry heading from one lap to the next,
so its whole drawing moves by the same amount as its starting square.
The northwest corner moves with the start of the lap, two squares
left and two up. The extra connector on the west side takes the ant
four squares farther south. The southwest corner therefore shifts by
$(-2,2)+(0,-4)=(-2,-2)$.

The diagram gives the four corner shifts. Follow the arrows from
the northwest, adding the displacement of one extra connector
at each arrow.
\begin{center}
\includegraphics[width=\linewidth]{art/shifts.pdf}
\end{center}
Each corner moves two squares outward in both coordinates.
This explains the shape of the proposed spiral. It remains to show
that the colors force the ant to follow it.

\section{The board after one lap}\label{sec:copy}
Let $S_k$ be the set of black squares after $t_k$ actual steps.
In particular, $S_0$ is the initial board and $S_1$ is the board
left by lap~0. To see how the colors move with the corners,
compare $S_1$ with the following enlargement of $S_0$.

\medskip\noindent
\emph{Enlarging a board.}\enspace
Draw a cut between columns $-1$ and $0$, and another between rows
$-1$ and $0$. These cuts divide the grid into four quarters.

Make four copies of the old board, one for each quarter. Slide
each copy by the shift of its corner and keep the part that lands
in its quarter. Together these four parts form the enlarged board.

\Needspace{13\baselineskip}
\medskip\noindent
\emph{Finding the partner.}\enspace
Choose a square $z$ on the enlarged board. Its color came from
a single square on the old board. We call that square the
\emph{partner} of $z$ and write it as $f(z)$.

To find the partner, undo the shift of the corner in $z$'s quarter.
For example, the southwest corner moved two squares left and two
down. If $z=(x,y)$ is in the lower left quarter, look two squares
right and two up on the old board. Thus its partner is
\mbox{$f(z)=(x+2,y+2)$}. The four cases are
\[
\begin{array}{c|cc}
 f(x,y) & x<0 & x\geq0\\ \hline
 y\geq0 & (x+2,y-2)&(x-2,y-2)\\
 y<0    & (x+2,y+2)&(x-2,y+2)
\end{array}
\]
A square in the enlarged copy is black exactly when its partner
was black. Thus a board with black set $S$ enlarges to a board
with black set
\[
 E(S)=\{z:f(z)\in S\}.
\]

\noindent
A single old square can supply more than one new square. In
Figure~\ref{fig:boards} the last column to the left of the cut is
$-1$. Its partner column is $-1+2=1$. The first column to the
right is $0$, whose partner column is $0-2=-2$. Thus the two halves
both use the four columns $-2,-1,0,1$. The four central rows are
also used twice.

\plate{boards}{\includegraphics[width=\linewidth]{art/boards.pdf}}{The 100 diamonds mark squares that are black after
lap~0 but white in the enlarged copy. Below, the two outlined
rectangles are shown in detail. The numbers under both grids
refer to columns of the initial board.}

\Needspace{9\baselineskip}
\noindent
\emph{The comparison.}\enspace
The enlarged copy has 773 black squares. All 773 are black after
lap~0, and so are exactly 100 other squares (Appendix~\bcheck{3}). Write $D=S_1\setminus E(S_0)$ for this fixed
set of 100 squares, marked by diamonds in Figure~\ref{fig:boards}.
Some were already black on the initial board. We have the
disjoint union
\begin{equation}\label{eq:first}
 S_1=E(S_0)\sqcup D.
\end{equation}

We shall prove that \emph{every} lap leaves an enlarged copy of
the board on which it began, with the same 100 extra black squares
in the same positions.

Outside $D$, each square starts lap~1 with the color its partner
had at the start of lap~0. If the proposed turns there repeat its
partner's turns in order, they will all agree with the rule, and
the two squares will also finish with the same color. We first
compare the turns, then show that all proposed laps after lap~0
miss $D$.

\section{Matching the visits}\label{sec:match}
Each square on the enlarged board has just one partner. Several
squares can have the \emph{same} partner. This is how a longer lap
can repeat the visits of a shorter one.

Look at the first turn in each connector along the south side.
The squares where these turns occur lie in a single row, two
rows lower on the proposed lap~1 than on lap~0. We need only
show their columns. Each line joins a starting square on lap~1
to its partner on lap~0. The shading marks the four central
columns and their two copies.
\begin{center}
\includegraphics[width=.98\linewidth]{art/copies.pdf}
\end{center}
\noindent
The two highlighted squares in columns $-1$ and $3$ on lap~1
share one partner, in column~$1$ on lap~0. Each of the other
eight starts on lap~0 is copied once. This accounts for all ten
starts on lap~1.

\medskip\noindent
\emph{All visits to a square.}\enspace
A square can be visited several times, even by different blocks.
Only a visit to that square can change its color. Starting on white,
the turns there must alternate $\R,\Le,\R,\ldots$ and starting on
black they must alternate $\Le,\R,\Le,\ldots$.
The time between visits makes no difference.

To find out what the spiral requires, trace~\eqref{eq:lap} with
the colors hidden. Write $T_k(z)$ for the list of turns made at
square $z$ on the proposed lap~$k$, in the order they occur.
Count a visit at the square where a step begins. If the lap misses
$z$, the list is empty.

\begin{lemma}[Comparison of visits]\label{lem:visits}
For every square $z$ and every $k\geq0$,
\begin{equation}\label{eq:lists}
 T_{k+1}(z)=T_k(f(z)).
\end{equation}
\end{lemma}

\noindent
To get the lists for the next lap, we enlarge the drawing of the
old lap by the same rule we used for colors. We will see how this
works in one quarter and then prove it for all four.

\Needspace{29\baselineskip}
\medskip\noindent
\emph{The lower left quarter.}\enspace
Slide the drawing of lap~0 two squares left and two down, placing
its southwest corner exactly over the southwest corner of lap~1.
For every square $z$ in the shaded quarter of Figure~\ref{fig:corner},
this slide brings $f(z)$ to $z$.

Start at the common corner and look back up the west side.
All eleven old connectors coincide with the last eleven of the
twelve new ones. Now look forward along the south side. All nine
old connectors coincide with the first nine of the ten new ones.

\plate{corner}{\includegraphics[width=\linewidth]{art/corner.pdf}}{Both drawings show the same stretch in blue. On
lap~1 the two extra connectors, shown in black, lie at its far ends.
Only the blue stretch enters the shaded quarter. The rows below
the drawings show the blocks in the order the ant traverses them.}

\noindent
A square may be visited both in a connector and in the corner.
Matching the entire stretch keeps all these visits together and
in order. The point still to prove is that no other part of either
drawing can enter the quarter, however large the laps become.

\Needspace{10\baselineskip}
\begin{proof}[Proof of Lemma~\ref{lem:visits}]
Fix $k$ and choose any one of the four quarters. Slide the whole
drawing of lap~$k$ by the shift of the corner in this quarter.
The shift takes $f(z)$ to $z$ for every square $z$ in the quarter,
even when $f(z)$ lies across a cut.

\medskip\noindent
\emph{What matches.}\enspace
The two copies of the corner start together with the same heading
by Section~\ref{sec:spiral}. They have the same turns, so they also
finish together with the same heading.

Trace the outgoing run forward from there. Each connector agrees
step for step until the shorter run ends. Only the last connector
of the longer run remains.

Now look at the ends of the two incoming runs. At the southwest,
southeast and northeast corners, each incoming run ends exactly
where the corner begins.

At the northwest corner the lap begins. Its incoming run, along
the north side, comes at the very end of the lap. It finishes two
squares west and two north of the start, facing north. The slide
that aligns the starts of the laps therefore aligns their ends too.

In all four cases we can trace the incoming runs backwards from
a common position and heading. To undo a step, move back one square
along the final heading and undo the turn. The connectors therefore
agree step for step from the end, leaving only the first connector
of the longer run.

The matching steps occur in the same order on both laps. In
particular, at the northwest we keep the corner and the west run
first, and the north run last.

\Needspace{8\baselineskip}
\medskip\noindent
\emph{Why this accounts for every visit.}\enspace
The two unmatched connectors lie next to other corners.
For example, in Figure~\ref{fig:corner} they lie next to the
northwest and southeast corners. It therefore helps to locate
each corner together with the last connector leading into it
and the first connector leading out.

On lap~0, every square $(x,y)$ visited during a corner or either
of its two neighboring connectors lies in that corner's own
quarter and satisfies
\[
 |x|\geq3\qquad\text{and}\qquad |y|\geq3
 \qquad\text{(Appendix~\bcheck{2}).}
\]
We can make the preceding match at any of the four corners.
In particular, the two connectors next to each corner move with it.
Each shift outward increases both absolute values by two. The
bound therefore holds on every lap.

The slide used in our comparison changes each coordinate by only
two. It cannot move any of these squares across a cut. Thus the
other three corners and both unmatched connectors stay outside
the chosen quarter.

It remains to exclude the two runs on the far sides. In a vertical
run every connector uses the same columns as the first, since each
is a vertical translate of it. The full run therefore stays on its
own side of the vertical cut, even after the slide. For a horizontal
run the same argument applies to the rows. In Figure~\ref{fig:corner}
this keeps the east run to the right and the north run above
the shaded quarter.

Thus on both drawings every visit in the chosen quarter belongs to
the matched stretch. For each $z$ in that quarter, the visits to
$f(z)$ on lap~$k$ and to $z$ on lap~$k+1$ give identical lists, as
claimed.
\end{proof}

\newpage
\Needspace{14\baselineskip}
\section{The hundred extra black squares}\label{sec:exceptions}
Recall the set $D$ from Section~\ref{sec:copy}. Its 100 squares, marked by diamonds
in Figure~\ref{fig:boards}, are black after lap~0 and white in the enlarged copy of
the initial board. The boards agree everywhere else. Their differences
can affect later turns only if the ant visits $D$.

\begin{lemma}\label{lem:avoid}
No proposed lap after lap~0 visits a square of $D$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:visits}, if one lap misses the partner $f(z)$ of a square $z$,
the next lap misses $z$.

Take a square $z\in D$. To determine whether lap~1 visits $z$,
we look for a visit to $f(z)$ on lap~0. For lap~2 we look for a
visit to $f(f(z))$ on lap~0, and so on (Figure~\ref{fig:partners}, left).

We can make all these checks on a single drawing of lap~0. Put a
blue dot at the partner of each diamond. Then mark the partner of
each new dot in the same way. Continue until no new dots appear (Figure~\ref{fig:partners}, right).

This process stops. In either coordinate, taking a partner moves a value
outside $[-2,2]$ two units toward zero. A value in that interval
stays in it. The dots therefore lie in a bounded part of the grid,
which contains only finitely many squares.

\par\addvspace{16pt}\noindent
\begin{minipage}{\linewidth}
\centering
\begingroup\setlength{\unitlength}{1bp}%
\begin{picture}(430,225)%
\put(0,0){\includegraphics{art/marks.pdf}}%
\put(67.500,148.200){\makebox(0,0)[l]{\color[HTML]{A23412}\fontsize{11.2}{13.2}\selectfont $z$}}
\put(97.500,118.200){\makebox(0,0)[l]{\color[HTML]{184A7D}\fontsize{11.2}{13.2}\selectfont $f(z)$}}
\put(127.500,88.200){\makebox(0,0)[l]{\color[HTML]{184A7D}\fontsize{11.2}{13.2}\selectfont $f(f(z))$}}
\put(102.000,216.000){\makebox(0,0)[]{\color[HTML]{17181B}\fontsize{10.7}{12.7}\selectfont \textit{\strut The first four partners of $z$}}}
\put(326.000,216.000){\makebox(0,0)[]{\color[HTML]{17181B}\fontsize{10.7}{12.7}\selectfont \textit{\strut All 100 diamonds}}}
\end{picture}\endgroup%
\captionof{figure}{Gray squares are those visited on lap~0. The enlarged view follows one diamond.
Each arrow points to the next partner, here two columns to the right and two rows down.
The right panel shows the dots from all 100 diamonds. No dot lies on a gray square.}\label{fig:partners}
\end{minipage}\par\addvspace{16pt}
\noindent
The calculation in Appendix~\bcheck{4} gives $1{,}012$ distinct dots. Lap~0 misses them all.

Every diamond and every dot has a dotted partner. Thus by Lemma~\ref{lem:visits},
\[
 \text{lap $k$ misses all the dots}
 \quad\Longrightarrow\quad
 \text{lap $k+1$ misses all the dots and diamonds.}
\]
Starting with lap~0, we conclude by induction that every later lap misses $D$.
\end{proof}

\Needspace{14\baselineskip}
\section{The infinite walk}\label{sec:proof}
In Section~\ref{sec:spiral} we ran the ant for one lap, then drew each longer lap
by adding a connector to each side. We now show that the colors left
by each lap force every turn of the next.

\begin{proof}[Proof of Theorem~\ref{thm}]
We prove by induction that the ant follows the laps in~\eqref{eq:lap}.
A square missed on one lap may be needed later. We therefore also
prove that each lap leaves an enlarged copy of its starting board
with the same 100 extra black squares,
\begin{equation}\label{eq:law}
 S_{k+1}=E(S_k)\sqcup D.
\end{equation}
Section~\ref{sec:spiral} gives the turns of lap~0, and~\eqref{eq:first} gives the board it leaves.

Suppose both claims hold for lap~$k$. The ant is now at the prescribed
start of lap~$k+1$, facing north, with black set $S_{k+1}$.

\Needspace{15\baselineskip}
We check the proposed turns one square at a time. At each square $z$,
start with its current color and read its list in order, flipping the
color after each entry. Each $\R$ must find white and each $\Le$
black. This check also gives the final color, unchanged if the list
is empty.

Compare $z$ with its partner $f(z)$ on the lap just completed. By Lemma~\ref{lem:visits},
\[
 \underbrace{T_k(f(z))}_{\text{turns made on lap $k$}}
 \quad=\quad
 \underbrace{T_{k+1}(z)\rlap{.}}_{\text{turns proposed for lap $k+1$}}
\]

\noindent
\emph{If $z\notin D$,} then by~\eqref{eq:law} $z$ starts lap~$k+1$ with the color
its partner had at the start of lap~$k$. Reading the same list
from the same color repeats exactly what happened at $f(z)$. Every
turn agrees with the rule, and the two squares finish with the same color.

\medskip\noindent
\emph{If $z\in D$,} then $z$ starts lap~$k+1$ black. Since the
union in~\eqref{eq:law} is disjoint, $z\notin E(S_k)$, so its partner
started lap~$k$ white. By Lemma~\ref{lem:avoid} the proposed lap misses $z$.
Both lists are therefore empty. There is no turn to check, and each
square keeps its color.

\medskip\noindent
Now follow the ant step by step. If it has followed the proposed
lap so far, it is at the prescribed square with the prescribed heading.
Only earlier visits to this square could have changed its color during
the lap. Those visits are precisely the earlier entries on its list,
so the color forces the next listed turn.

Thus the ant follows lap~$k+1$. Each square outside $D$ now has the
color its partner had at the end of lap~$k$, when the black set was
$S_{k+1}$. The squares in $D$ remain black and their partners were
white. Hence
\[
 S_{k+2}=E(S_{k+1})\sqcup D.
\]
This completes the induction. As calculated in Section~\ref{sec:spiral}, the ant
traces an expanding square spiral with $2{,}488+128k$ steps on lap~$k$.

\Needspace{13\baselineskip}
\medskip\noindent
\emph{Excluding a period.}\enspace
Increasing lap lengths alone do not rule out a periodic sequence
of turns. Fix a positive integer $P$. We will find two different
turns exactly $P$ steps apart, as late in the walk as we please.

Lap~$k$ has $11+k$ connectors on the west side. Once $11+k\ge P$, take the last $P$ of them, just before
the southwest corner~$B$.

Each connector $V$ takes 32 steps, so the first of these connectors
starts $32P$ steps before~$B$. The blocks $V$ and $B$ agree for fifteen turns.
Their sixteenth turns are $\Le$ and $\R$ (Appendix~\bcheck{1}), again $32P$
steps apart. From this $\Le$ to this $\R$, mark turns at intervals of $P$ steps.

\par\addvspace{7pt}\noindent
\begingroup\centering\setlength{\unitlength}{1bp}\small
\begin{picture}(410,29)
\put(0,0){\includegraphics{art/intervals.pdf}}
\put(29,23){\makebox(0,0){\color{indigo}$\Le$ in $V$}}
\put(381,23){\makebox(0,0){\color{indigo}$\R$ in $B$}}
\put(205,23){\makebox(0,0){\itshape 32 intervals of $P$ steps}}
\end{picture}\par\endgroup
\addvspace{7pt}\noindent
The turns at the two ends differ, so they must also differ across
at least one of the 32 intervals. If that interval begins at step
$t$, then $a(t)\ne a(t+P)$. We can do this on every sufficiently
late lap, so $t$ can be arbitrarily large. This excludes every
eventual period, including~104.
\end{proof}

\section*{Use of AI}
AI agents played a central role in designing and conducting the search
that found the counterexample, developing the proof, formalizing it in Lean,
performing computational checks, preparing figures, and drafting and
reviewing the manuscript.

We used OpenAI Codex (GPT-6 Astra, GPT-6.2 Astra and GPT-6.3 Astra) and
Anthropic Claude (Fable~5.1, Fable~5.2 and Opus~5.5).

\Needspace{14\baselineskip}

\clearpage
\appendix
\section{The starting configuration}\label{app:grid}
The grid below has 86 rows and 78 columns. Each \texttt{X} is black.
All other squares are white, including those outside the rectangle.
Save the rows as \texttt{board.txt} for the calculation in
Appendix~\ref{app:code}.

The top left square is $(-38,46)$. Moving right adds one to $x$,
and moving down subtracts one from $y$. The ant starts facing north
at $(-8,40)$, in row~7 and column~31 counting from one. The Lean
statement places the ant at the origin, which amounts to adding
$(8,-40)$ to every position.
\par\medskip
\newsavebox{\startgrid}
\begin{lrbox}{\startgrid}
\begin{BVerbatim}[fontsize=\gridfont,baselinestretch=1]
................XX..XX........................................................
...........XX..X..XXXXX.......................................................
......XX..X..X..X...XX.X..............................................XX......
.....X..X..X...X...X.X.XX..............................................XX.....
....XXX...X...XX..XX.X.X.X..........................................X.XX.X....
....X.XXXXX..X...X...XX..XX........................................XX.X..X....
................XX..XXX..X.X......XX..XX..XX..XX..XX..XX..XX..XX..X.X.X.X.....
......XXXXXX...X...X..X.X..XX.X.XXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXX.XX.X.......
.......X.XXXXX....XX..XX...X.X.X..XX..XX..XX..XX..XX..XX..XX..XX...XX.XX.X....
........X........X...X.X..X..XX....................................XX.....X...
.........X..........XX.X.X...XXX...................................X......X...
.........X.........X........X......................................X..........
........XXX...........XXX..X..................................................
........XXX..........X..X.X...............................................X...
.........X..............XX.................................................X..
.........X.............X...................................................X..
........XXX...................................................................
........XXX...................................................................
.........X.................................................................X..
.........X................................................................X.X.
........XXX.................................................................X.
........XXX.............................................................X..X..
.........X...............................................................X....
.........X............................................................X..XX.X.
........XXX............................................................X...X.X
........XXX.........................................................X..XX....X
.........X...........................................................X...X..X.
.........X........................................................X..XX..XX.X.
........XXX........................................................X...X...XXX
........XXX.....................................................X..XX..XXXXXXX
.........X.......................................................X...XXXX...X.
.........X....................................................X..X.XXX...XXX..
........XXX....................................................XXX....X...X...
........XXX....................................................X...X...XXX....
.........X......................................................X...X...X.....
.........X.......................................................X...XXX......
........XXX.......................................................X...X.......
........XXX........................................................XXX........
.........X.........................................................XX.........
.........X.........................................................XX.........
........XXX........................................................XXX........
........XXX........................................................XXX........
.........X..........................................................X.........
.........X..........................................................X.........
........XXX........................................................XXX........
........XXX........................................................XXX........
.........X..........................................................X.........
.........X..........................................................X.........
........XXX........................................................XXX........
........XXX........................................................XXX........
.........X..........................................................X.........
.........X..........................................................X.........
........XXX........................................................XXX........
........XXX........................................................XXX........
.........XX.........................................................X.........
.........XX.........................................................X.........
........XXX........................................................XXX........
.......X...X.......................................................XXX........
......XXX...X.......................................................X.........
.....X...X...X......................................................X.........
....XXX...X...X....................................................XXX........
...X...X....XXX....................................................XXX........
..XXX...XXX.X..X....................................................X.........
.X...XXXX...X.......................................................X.........
XXXXXXX..XX..X.....................................................XXX........
XXX...X...X........................................................XXX........
.X.XX..XX..X........................................................X.........
.X..X...X...........................................................X.........
X....XX..X.........................................................XXX........
X.X...X............................................................XXX........
.X.XX..X..............................................X.............X.........
....X...............................................XX..............X.........
..X..X..X..........................................X.X..X..........XXX........
.X......X.........................................X..XXX...........XXX........
.X.X...XX........................................X........X.........X.........
..X.XX.XX...XX..XX..XX..XX..XX..XX..XX..XX..XXXXX...X.X.XX..........X.........
.....X.XX.XXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXXX..X..X.X...X........X........
...X.X.X.X..XX..XX..XX..XX..XX..XX..XX..XX..XX..X.X...XX..XX....XXXXX.X.......
..X..X.XX........................................XX..X.X..X...X...XXXXXX......
..X.XX.X..........................................X.X..XXX..XX................
...XX..............................................XX..XX...X...X..XXXXX.X....
....XX..............................................X.X.X.XX..XX...X...XXX....
.....................................................XX.X.X...X...X..X..X.....
......................................................X.XX...X..X..X..XX......
.......................................................XXXXX..X..XX...........
........................................................XX..XX................
\end{BVerbatim}
\end{lrbox}
\begin{center}
\resizebox{.988\linewidth}{1.089\linewidth}{\usebox{\startgrid}}
\end{center}

\clearpage
\section{Checking one lap}\label{app:code}
Save the code in this appendix as \texttt{check.py} beside
\texttt{board.txt} from Appendix~\ref{app:grid}.
Run \mbox{\texttt{python3 check.py}} with assertions enabled.
Only the Python standard library is needed.

All four checks use one lap of $2{,}488$ steps. The program keeps the
initial black squares in \texttt{S} and updates a copy, \texttt{black}.
The ant's position is \texttt{p} and its heading is the unit vector
\texttt{d}. For each step~\texttt{i}, \texttt{site[i]} records the square
where the step begins and \texttt{word[i]} the turn made there.

\newcounter{checkblock}
\renewcommand{\FancyVerbFormatLine}[1]{%
  \ifnum\pdfmatch{B[.][1-4]}{\detokenize{#1}}>0\relax
    \stepcounter{checkblock}%
    \hypertarget{check.\arabic{checkblock}}{\bfseries\color{indigo}#1}%
  \else#1\fi}
\begin{Verbatim}[fontsize=\codefont,baselinestretch=1]
# B.1 The first lap
from pathlib import Path

if not __debug__:
    raise SystemExit("Run with assertions enabled.")

rows = Path(__file__).with_name("board.txt").read_text().splitlines()
assert len(rows) == 86
S = set()
for i, row in enumerate(rows):
    assert len(row) == 78 and set(row) <= {".", "X"}
    for j, cell in enumerate(row):
        if cell == "X":
            S.add((j - 38, 46 - i))
assert len(S) == 741

def step(p, d, turn):
    x, y = p
    a, b = d
    u, v = (-b, a) if turn == "L" else (b, -a)
    return (x + u, y + v), (u, v)

# Record each square before turning, flipping and moving.
black = S.copy()
site, word = [], ""
p, d = (-8, 40), (0, 1)
for i in range(2488):
    site.append(p)
    if p in black:
        turn = "L"
        black.remove(p)
    else:
        turn = "R"
        black.add(p)
    word += turn
    p, d = step(p, d, turn)
assert (p, d) == ((-10, 42), (0, 1))

# Read the three blocks from the record.
B, V = word[:303], word[-32:]
# The other three corners start at steps sw, se and ne.
sw = len(B + V * 11)
se = sw + len(B + V * 9)
ne = se + len(B + V * 9)
A = word[ne:ne + 363]
assert V == "RRRLRLLLLRRRRLRLLLLRLRRRRLLLLRLR"
assert word == B + V*11 + B + V*9 + B + V*9 + A + V*9
assert V[:15] == B[:15] and (V[15], B[15]) == ("L", "R")
\end{Verbatim}
\newpage
\begin{Verbatim}[fontsize=\codefont,baselinestretch=1]
# Trace each block from the origin facing north (Figure 2).
def motion(block):
    p, d = (0, 0), (0, 1)
    for turn in block:
        p, d = step(p, d, turn)
    return p, d

assert motion(V) == ((-4, 0), (0, 1))
assert motion(B) == ((-24, -5), (-1, 0))
assert motion(A) == ((-34, -7), (-1, 0))

# B.2 Each corner and the connector on either side
# The last two entries give the signs of x and y in this quarter.
corners = [(0, B, -1, 1), (sw, B, -1, -1),
           (se, B, 1, -1), (ne, A, 1, 1)]
for start, block, sx, sy in corners:
    first = start - len(V)
    stop = start + len(block) + len(V)
    for i in range(first, stop):
        # Negative indices select the last V of this same lap.
        x, y = site[i]
        assert sx * x >= 3 and sy * y >= 3

# B.3 The enlarged copy and the 100 extra black squares
def f(z):
    x, y = z
    old_x = x + 2 if x < 0 else x - 2
    old_y = y + 2 if y < 0 else y - 2
    return old_x, old_y

# Try the four squares that could have (x, y) as partner.
E = set()
for x, y in S:
    for u in (x - 2, x + 2):
        for v in (y - 2, y + 2):
            if f((u, v)) == (x, y):
                E.add((u, v))
assert E.issubset(black)
D = black - E
assert (len(E), len(black), len(D)) == (773, 873, 100)
# Some of the 100 were black at the outset.
assert D.intersection(S)

# B.4 The partners of the diamonds and of all the dots
U = set(site)
dots = set()
new_dots = {f(z) for z in D}
while new_dots:
    dots.update(new_dots)
    new_dots = {f(z) for z in new_dots} - dots

assert len(dots) == 1012
assert dots.isdisjoint(U)
assert all(f(z) in dots for z in D.union(dots))
print(len(S), len(E), len(black), len(D), len(dots))
\end{Verbatim}

\noindent
The first four numbers count black squares. The last counts the dots in Figure~\ref{fig:partners}.
\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
Initial board & Enlarged copy & After lap~0 & Extra squares & Dots \\
\midrule
741 & 773 & 873 & 100 & $1{,}012$ \\
\bottomrule
\end{tabular*}
\end{center}
\end{document}